\documentclass[11pt,a4paper,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{[<DF503F7BD5E6D0EAC750166A70114005><DF503F7BD5E6D0EAC750166A70114005>]}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,xurl,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[textwidth=158mm,textheight=237mm,headheight=14pt,headsep=16pt]{geometry}
\definecolor{ink}{HTML}{164956}
\definecolor{loss}{HTML}{9E411D}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Ke Yu},
pdftitle={Local Green functions and the multiplicity of the second eigenvalue}]{hyperref}
\usepackage{bookmark}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{F}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\bball}{\mathcal B}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\title[Local Green functions and eigenvalue multiplicities]{Local Green functions and the multiplicity of the second eigenvalue}
\author{Ke Yu}
\thanks{Preprint, version 1.0. ORCID \href{https://orcid.org/0009-0005-8320-6534}{0009-0005-8320-6534}.}
\date{}
\begin{document}
\begin{abstract}
In a connected graph on $n$ vertices of maximum degree $\Delta\ge2$,
the second largest adjacency eigenvalue has multiplicity
$O(n\log\Delta/\log n)$. The constant is uniform over all positive
edge weights. More generally, let $A$ be the weighted adjacency
matrix and let $C$ be Hermitian with $|C_{uv}|\le A_{uv}$. For
$2\le j\le n$, at most $26n/(1+\log_\Delta(n/j))$ eigenvalues
of $C$ reach or exceed the $j$th largest eigenvalue of $A$.

The proof uses a local test for the inertia of a matrix. If $I-J$
is positive definite on every ball of radius $R$ in the support
graph of a symmetric nonnegative matrix $J$ with zero diagonal,
then $I-J$ has at most $O(n/R)$ nonpositive eigenvalues. We order
the vertices at random and bound the error in a triangular
factorization by counting the distinct vertices of first-return
walks. The total weight of returns that leave a smaller ball
controls the random pivot from below. We also bound a truncated
sum of reciprocal eigenvalues by the sum of local inverse
diagonals, with a fractional term at the cutoff. A weighted
version applies to the entrywise square of a correlation matrix.
\end{abstract}
\maketitle
\section{Introduction}

Let $A$ be the adjacency matrix of a finite connected graph. We allow
a positive real weight on each edge. The diagonal is zero, the support
graph is simple, and degrees count neighbors. Write
$\lambda_1(A)\ge\cdots\ge\lambda_n(A)$ for the ordered eigenvalues,
including multiplicities. The first eigenvalue is simple by the
Perron--Frobenius theorem. Our first result bounds the multiplicity
at any subsequent position.

\begin{theorem}\label{th:graph}
Let the support graph of $A$ have maximum degree $\Delta\ge2$.
For every Hermitian $C$ with $|C_{uv}|\le A_{uv}$ and every $2\le j\le n$,
\[
 \#\{k:\lambda_k(C)\ge\lambda_j(A)\}
                  \le \frac{26n}{1+\log_\Delta(n/j)}.
\]
In particular, the multiplicity of the
second eigenvalue is $O(n\log\Delta/\log n)$, for both ordinary
and normalized adjacency.
\end{theorem}

Here and below the threshold in a comparison of two different
matrices is taken from the nonnegative majorant. The degree dependence
is uniform even when weights vary with $n$. A count in a window
below the threshold will also depend on the ratio of the largest
to the smallest edge weight. Normalized adjacency is
covered by taking $A_{uv}=1/\sqrt{\deg(u)\deg(v)}$ on every edge.

\subsection{Background}
For unweighted graphs, Jiang, Tidor, Yao, Zhang and
Zhao \cite[Theorem~2.2]{JTYZZ} bounded the multiplicity of the
$j$th eigenvalue by $O_{\Delta,j}(n/\log\log n)$. This was a key step in their theorem on equiangular lines.
For fixed $\Delta$ and $j$, Theorem~\ref{th:graph} replaces the
iterated logarithm by a logarithm. For the second eigenvalue,
this gives the improvement requested by Zhao
\cite[p.~2, following Theorem~2]{Zhao}. Haiman, Schildkraut, Zhang and
Zhao \cite[Question~1.2 and Theorem~1.5]{HSZZ} ask for the correct
order and give examples with maximum degree four and multiplicity
at least of order $\sqrt{n/\log n}$. The gap in orders remains.
In the case of bounded-degree expanders the logarithmic upper
bound already appears in \cite[Remark~1.3]{HSZZ}.

Several related results concern different regimes. McKenzie, Rasmussen
and Srivastava \cite[Theorem~1.2]{MRS} bound the number of eigenvalues
in a window at the second eigenvalue of normalized adjacency. For
weighted finite graphs, Fraczyk, Hayes, Sudan and Zhao
\cite[Theorem~2.1]{FHSZ} relate the spectral mass just below a level
to the mass strictly above it. We give a window estimate in
Section~\ref{sec:graphs} with a polynomial relation between the two
scales. The distinction between exact and approximate multiplicity
matters here. Haiman et al.\ \cite[Theorems~1.6 and~1.7]{HSZZ}
exhibit the obstruction to a logarithmic denominator throughout a
window of order $1/\log n$. Balla and Buci\'c
\cite[Theorems~1.4 and~1.5]{BB} give bounds in terms of the
second eigenvalue and the local growth of the graph. Their first
bound also applies to disconnected graphs. Ge and Liu
\cite[Theorem~3]{GL} obtain a bound independent of $n$ for fixed
$\Delta$ when $\lambda_2(A)\le\lambda<3/\sqrt{2}$ with $\lambda$
fixed, in the unweighted connected case. Our connectivity
assumption in Theorem~\ref{th:graph} is essential, as disjoint
copies of the same graph show.

\subsection{The local statement}
For a real symmetric entrywise nonnegative matrix $J$ with zero
diagonal, let $\bball_r(i)$ be the closed ball of radius $r$ in the
graph of its positive entries. We use $D[S,T]$ for a rectangular
submatrix and $D[S]$ for a principal submatrix. A matrix is positive
definite on a set if its principal submatrix there is positive
definite. We write $M_D=I-D$. Whenever the indicated inverse exists
put
\[
                 a_i(r)=\big(M_J[\bball_r(i)]^{-1}\big)_{ii}.
\]
These are diagonal entries of local Green functions.
The following estimate is the main tool of the paper.

\begin{theorem}\label{th:main}
Suppose $M_J$ is positive definite on every ball of radius $3l+1$,
where $l\ge1$ is an integer. Put $b=2n/(l+2)$. For every Hermitian
$C$ with $|C_{ij}|\le J_{ij}$,
\begin{equation}\label{eq:inertia}
                \#\{k:\lambda_k(C)\ge1\}\le b .
\end{equation}
Assume in addition positive definiteness on the balls of radius $4l+1$.
Let $W$ be any positive diagonal matrix and let
$\nu_1\le\cdots\le\nu_n$ be the eigenvalues of
$W^{-1/2}M_C W^{-1/2}$. Define
\[
              \omega_j(b)=\min\{1,\max\{0,j-b\}\}.
\]
Then $\nu_j>0$ for $j>b$ and
\begin{equation}\label{eq:inverse}
      \sum_{j>b}\frac{\omega_j(b)}{\nu_j}
                         \le\sum_{i=1}^n W_{ii}\,a_i(4l+1).
\end{equation}
In particular, for $\delta\ge0$,
\begin{equation}\label{eq:count}
     \#\{j:\nu_j\le\delta\}
           \le b+\delta\sum_i W_{ii}\,a_i(4l+1).
\end{equation}
\end{theorem}

The full terms in \eqref{eq:inverse} include every index
$j>\lceil b\rceil$. If $b$ is nonintegral, the term at $\lceil b\rceil$
has weight $1-\{b\}$, where $\{b\}$ denotes the fractional part.
This convention gives the exact additive term in \eqref{eq:count}.
No uniform lower bound on the local eigenvalues is needed for
\eqref{eq:inertia}. There is no assumption on the norm of $J$ on the
whole graph.

\subsection{Method and a second application}
For a fixed order, we orthogonalize each coordinate against its
predecessors within distance $l$, using the form $I-C$. The
correlations left over in the transformed form can be large for a
particular order. We show that the expected sum of their squares is
at most $2n/(l+2)$. A single first return that contributes to this
error must leave the ball. Its starting vertex comes last among the
distinct vertices it visits with probability at most $1/(l+2)$.
The same family of returns, without the order restriction, controls
the potentially small denominator in the orthogonalization.

Related triangular factors for positive definite matrices are used
in factorized sparse approximate inverses and in sparse inverse
Cholesky approximation \cite{KY,SKO}. The column formula of
\cite[Theorem~2.1]{SKO} agrees with our local normalization
after reversal of the order for a positive definite input. Walk expansions of local
inverses are also classical \cite{MJW}. Here the global form can
be indefinite. The estimate on ordered first returns allows us to
control its inertia and then its inverse on a large subspace.

Our starting problem concerns the square of a Gram matrix, taken
entry by entry. In energy comparisons with signed unions of real
mutually unbiased bases, a set of vectors left after pairing
approximately opposite points can have many small eigenvalues in
this square. Section~\ref{sec:gram} shows how local inverse bounds
force the corresponding directions onto coordinates with a narrow
range of physical covariance eigenvalues. The result is stated for
arbitrary correlation matrices satisfying explicit inequalities.

\section{A triangular factor from a random order}\label{sec:pivot}

Assume throughout this section that $M_J$ is positive definite on
every ball of radius $3l+1$. If $U$ is contained in such a ball,
then $\|J[U]\|_{\op}<1$. Indeed the absolute value of its quadratic
form at a vector is bounded by the form at the vector of absolute
values. This also bounds $\|C[U]\|_{\op}<1$. In particular
\begin{equation}\label{eq:entry}
  \big| (M_C[U]^{-1})_{ij}\big|
          \le (M_J[U]^{-1})_{ij}
          =\sum_{k\ge0}(J[U]^k)_{ij}.
\end{equation}
The last quantity increases when $U$ is enlarged within the
allowed ball. All entrywise comparisons of arrays on different
index sets use extension by zero.

\subsection{Local orthogonalization}
Fix a total order and write $j\lhd i$ if $j$ precedes $i$.
Put $S_i=\{j\lhd i:\dist(i,j)\le l\}$. For $D=J,C$ set
\begin{equation}\label{eq:pivot}
 g_i^D=M_D[S_i]^{-1}D[S_i,i],\qquad
 d_i^D=1-D[i,S_i]g_i^D,\qquad b_i^D=\frac{e_i+g_i^D}{\sqrt{d_i^D}} .
\end{equation}
Here $e_i$ is the coordinate unit vector and an empty set gives
$g_i^D=0$. The Schur complement gives $d_i^D>0$.
Equation~\eqref{eq:entry} gives $|g_i^C|\le g_i^J$,
$d_i^C\ge d_i^J$ and $|b_i^C|\le b_i^J$ entrywise.
The matrix $B_D$ with columns $b_i^D$ is invertible by triangularity.
Each column has unit quadratic form, so
\begin{equation}\label{eq:trans}
                  B_D^* M_D B_D=I-H_D
\end{equation}
defines a Hermitian $H_D$ with zero diagonal.

On the earlier vertices the vector $M_D(e_i+g_i^D)$ vanishes on
$S_i$ and equals $-w_i^D$ on its complement, where
\[
     w_i^D(j)=
     \begin{cases}
        D[j,S_i]g_i^D,&j\lhd i,\ \dist(i,j)=l+1,\\
        0,&\text{otherwise}.
     \end{cases}
\]
Consequently
\begin{equation}\label{eq:err}
     (H_D)_{ji}=(b_j^D)^*w_i^D/\sqrt{d_i^D}
        \quad(j\lhd i),\qquad |(H_C)_{ji}|\le (H_J)_{ji}.
\end{equation}
In particular $H_J$ is entrywise nonnegative. An error entry can
only connect centers at distance at most $2l+1$.

\begin{lemma}\label{lem:compare}
Let $F$ be any index set on which $M_J$ is positive definite.
For $i\in F$, write $b_i^F$ for the $J$ column of \eqref{eq:pivot}
constructed with all predecessors of $i$ in $F$. Then
\[
                    \sum_{i\in F}b_i^F(b_i^F)^*=M_J[F]^{-1}.
\]
If $\{i\}\cup S_i\subseteq F$, then $0\le b_i^J\le b_i^F$.
In particular $(B_C B_C^*)_{kk}\le a_k(2l)$ for every $k$.
\end{lemma}
\begin{proof}
With all predecessors present the residual vanishes at each earlier
vertex, so the triangular columns are orthonormal for the positive
form on $F$. This gives the identity. Enlarging the predecessor set
increases $g_i^J$ entrywise and decreases the positive denominator
by \eqref{eq:entry}. Finally the columns contributing to row $k$
have centers within distance $l$ of $k$ and all their predecessor
sets are inside $\bball_{2l}(k)$. Use $F$ equal to that ball and
$|b_i^C|\le b_i^J$.
\end{proof}

\subsection{First returns}
A walk has weight equal to the product of its edge weights in $J$.
A first return to $i$ is a positive-length walk from $i$ to $i$ with
no internal visit to $i$. Its internal vertices may repeat.

\begin{lemma}\label{lem:return}
For a uniformly random ordering of the $n$ vertices,
\[
                  \E\|H_J\|_{\HS}^2\le \frac{2n}{l+2}.
\]
\end{lemma}
\begin{proof}
Fix $i$ and put $F=\{j\lhd i:\dist(i,j)\le3l+1\}$. In the proof
write $g=g_i^J$, $d=d_i^J$, $w=w_i^J$. If $j\lhd i$ and
$(b_j^J)^*w\ne0$, then $\dist(i,j)\le2l+1$. Hence
$\{j\}\cup S_j\subseteq F$. By \eqref{eq:err} and
Lemma~\ref{lem:compare},
\begin{equation}\label{eq:w}
          \sum_{j\lhd i}(H_J)_{ji}^2
                   \le \frac{w^* M_J[F]^{-1} w}{d}.
\end{equation}
Set $v=J[F,i]$. Its support is in $S_i$, since $l\ge1$. On $F$ we
have $w=v-M_J[F]g$ and $g^*M_J[F]g=v^*g$. Thus
\begin{equation}\label{eq:exits}
          w^* M_J[F]^{-1} w
                   = v^*M_J[F]^{-1}v-v^*g .
\end{equation}
By the series \eqref{eq:entry}, the first term on the right counts
the weight of all first returns to $i$ with internal vertices in $F$.
The second term counts the subfamily staying inside $\bball_l(i)$.
The difference counts those that leave this smaller ball.
Figure~\ref{fig:returns} illustrates the distinction.

Let $T_i$ be the weight of all first returns in $\bball_{3l+1}(i)$
that leave $\bball_l(i)$, now with no order restriction. The
total weight of \emph{all} first returns in the larger ball
is strictly less than one, by the positive diagonal Schur
complement at $i$. The walks of weight $v^*g$ and those of weight
$T_i$ are disjoint. Hence
\begin{equation}\label{eq:den}
                          d=1-v^*g\ge T_i .
\end{equation}
In particular the small denominator in \eqref{eq:w} is bounded
below by a deterministic quantity associated with these same walks.
Write $N_i=w^*M_J[F]^{-1}w$. For $T_i>0$ the pointwise inequality
$N_i/d\le N_i/T_i$ gives
$\E(N_i/d)\le (\E N_i)/T_i$ before we estimate the numerator.
No independence assumption on $N_i$ and $d$ is needed.

Each walk counted by $T_i$ visits at least $l+1$ distinct internal
vertices, since it reaches distance $l+1$ from $i$. For it to
contribute to \eqref{eq:exits}, all these vertices must precede $i$.
If it visits $h$ distinct internal vertices the probability is exactly
$1/(h+1)$. Summing nonnegative terms gives
$\E(w^* M_J[F]^{-1} w)\le T_i/(l+2)$. When $T_i=0$ the numerator
vanishes for every order.
Thus the expected sum in \eqref{eq:w} is at most $1/(l+2)$.
Sum over $i$ and count both triangles of $H_J$.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=0.91cm,y=0.8cm,>=Stealth,font=\small,
vt/.style={circle,draw=ink,line width=.8pt,fill=white,minimum width=5.5pt,inner sep=0pt},
arcpath/.style={draw=ink,line width=1pt,->,shorten >=3pt,shorten <=3pt},
outpath/.style={arcpath,draw=loss}]
\fill[ink!6,rounded corners=4pt] (-.65,-1.2) rectangle (4.74,1.32);
\draw[ink!55,dashed] (4.74,-1.28)--(4.74,1.37);
\coordinate (p0) at (0,0);
\coordinate (p1) at (1.7,0);
\coordinate (p2) at (3.45,0);
\coordinate (p3) at (5.99,0);
\draw[arcpath] (p0) to[bend left=36] (p1);
\draw[arcpath] (p1) to[bend left=36] (p2);
\draw[arcpath] (p2) to[bend left=36] (p1);
\draw[arcpath] (p1) to[bend left=36] (p0);
\draw[outpath] (p2) to[bend left=34] (p3);
\draw[outpath] (p3) to[bend left=34] (p2);
\foreach \x/\lab in {0/i,1/u,2/v,3/w}{
 \node[vt] at (p\x) {};
 \node[below=4pt] at (p\x) {$\lab$};
}
\node[text=ink] at (2.0,1.02) {$\bball_{2}(i)$};
\node[text=loss] at (6,1.02) {exit};
\draw[black!30] (6.95,-1.13)--(6.95,1.24);
\node[anchor=west] at (7.30,.87) {First return to $i$};
\node[anchor=west] at (7.30,.20) {$i,u,v,\textcolor{loss}{w},v,u,i$};
\node[anchor=west] at (7.30,-.64) {$\Pr(u,v,w\lhd i)=1/4$};
\end{tikzpicture}
\caption{For $l=2$ the walk shown exits the ball and uses three
distinct internal vertices. Revisits do not change the order probability.
The path drawn here has no shortcuts.}
\label{fig:returns}
\end{figure}

\begin{proof}[Proof of \eqref{eq:inertia}]
Choose an order with $\|H_J\|_{\HS}^2\le b$. It works simultaneously
for every $C$ by \eqref{eq:err}. By congruence in \eqref{eq:trans}
the number of nonpositive eigenvalues of $M_C$ is the number of
eigenvalues of $H_C$ at least one. This is at most
$\|H_C\|_{\HS}^2\le b$.
\end{proof}

\section{Local Green functions and reciprocal eigenvalues}\label{sec:green}

We keep the order at the end of Section~\ref{sec:pivot}.
There are two useful consequences of the triangular factor, one for
each diagonal entry and one for the whole trace.

\begin{proposition}\label{prop:compression}
Under the assumptions of \eqref{eq:inertia}, for every
$0<\theta<1$ there is a subspace of codimension at most $b/\theta^2$
on which $M_C$ is positive definite. If $U$ is an isometry onto this
subspace, then
\[
         \big(U(U^*M_C U)^{-1}U^*\big)_{ii}
                               \le \frac{a_i(2l)}{1-\theta}.
\]
\end{proposition}
\begin{proof}
Let $V$ be an isometry onto the spectral subspace of $H_C$ for
eigenvalues at most $\theta$. Its codimension is at most
$\|H_C\|_{\HS}^2/\theta^2$. On putting $Y=B_CV$, we have
$Y^*M_C Y\succeq(1-\theta)I$. If $U$ is an isometry onto the range
of $Y$, then
\[
   U(U^*M_C U)^{-1}U^*=Y(Y^*M_CY)^{-1}Y^*
                  \preceq (1-\theta)^{-1}B_C B_C^* .
\]
The equality follows by a change of basis in the range.
Use Lemma~\ref{lem:compare}.
\end{proof}

The following extra two terms of a geometric series remove the
factor $1/(1-\theta)$ in the trace bound. They also allow the same
additive loss as in the inertia estimate.

\begin{lemma}\label{lem:quadratic}
Under the radius $4l+1$ assumption let
$f(t)=1+t+t^2$ and $X=B_C f(H_C)^{1/2}$. Then $X$ is invertible and
\begin{equation}\label{eq:cube}
        X^*M_C X=I-H_C^3,\qquad (XX^*)_{kk}\le a_k(4l+1).
\end{equation}
\end{lemma}
\begin{proof}
The polynomial is positive on the real line and satisfies
$(1-t)f(t)=1-t^3$, which gives the first assertion by
\eqref{eq:trans}. For the diagonal, take entrywise absolute values
in the expansion to obtain
\[
               (XX^*)_{kk}\le (B_J f(H_J)B_J^*)_{kk}.
\]
We can evaluate this last diagonal entry entirely on
$F=\bball_{4l+1}(k)$. In fact repeat the triangular construction
on $F$ with the same order, taking predecessor sets $S_i\cap F$,
where distance is still measured in the original graph. Denote
the resulting two matrices for $J$ by $B,H$.
If $\dist(k,i)\le3l+1$, column $i$ of $B$ agrees with the
original column, extended by zero. Row $k$ of $B$ uses centers
within distance $l$, and row $k$ of $BH$ uses centers within
distance $3l+1$ by \eqref{eq:err}. For these products both
columns determining each required entry of $H$ are unchanged.
Thus the constant, linear and quadratic terms in the diagonal
all agree, the last one being $\|e_k^*BH\|^2$.

On $F$, the matrix $I-H=B^*M_J[F]B$ is positive definite and
$H$ is symmetric and entrywise nonnegative. Hence $\|H\|_{\op}<1$,
and termwise comparison gives, entrywise,
\[
       B f(H) B^*\le B(I-H)^{-1}B^*=M_J[F]^{-1}.
\]
Taking diagonal entry $k$ proves \eqref{eq:cube}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:inverse} and \eqref{eq:count}]
Discard the $k$ eigenvectors of $H_C$ with eigenvalues at least one.
Let the columns of $V$ be the remaining orthonormal eigenvectors,
with eigenvalues $\mu_j<1$. Write
\[
 D=\diag(1-\mu_j^3),\qquad D_0=\diag\big(1-\max\{\mu_j,0\}^3\big).
\]
Then $0\prec D_0\preceq I$, $D_0\preceq D$ and
\begin{equation}\label{eq:lost}
             k+\tr(I-D_0)\le\tr H_C^2\le b .
\end{equation}
Set $Y=W^{1/2}XV$ and $Z=Y D^{-1/2}$. The form of
$W^{-1/2}M_C W^{-1/2}$ on the columns of $Z$ is the identity
by \eqref{eq:cube}. Its compression to their span has positive
eigenvalues $\xi_1\le\cdots\le\xi_{n-k}$. The inverse eigenvalues
$1/\xi_j$ in decreasing order are the eigenvalues of $Z^*Z$, as
seen by orthonormalizing the columns of $Z$.

By \eqref{eq:lost}, $\tr D_0\ge(n-k)-(b-k)=n-b$.
For a positive contraction of trace at least $n-b$, the minimum
of its trace pairing with $Z^*Z$ is obtained by putting its weight
on the smallest eigenvalues, with one fractional weight if needed.
Indeed in an eigenbasis of $Z^*Z$ only the diagonal entries of the
contraction occur, and they lie in $[0,1]$. With the reciprocals
ordered from largest to smallest, removing mass $b-k$ from the
front leaves precisely the weights $\omega_{j+k}(b)$. Using \eqref{eq:lost}
and then \eqref{eq:cube} yields
\[
 \sum_{j=1}^{n-k}\frac{\omega_{j+k}(b)}{\xi_j}
       \le \tr(ZD_0 Z^*)\le \tr(ZD Z^*)=\|Y\|_{\HS}^2
       \le \sum_i W_{ii}a_i(4l+1).
\]
By interlacing $\nu_{j+k}\ge\xi_j>0$, proving \eqref{eq:inverse}.
If $m$ eigenvalues are at most $\delta>0$, their contribution is at
least $(m-b)_+/\delta$. The case $\delta=0$ follows by inertia.
\end{proof}

\subsection{Sharpness and endpoints}
On a cycle of length $2R+2$, give each edge weight $1/2$.
Every ball of radius $R$ induces a proper path with spectral radius
less than one, and the constant vector on the cycle has eigenvalue
one. Disjoint unions of such cycles show that the order $n/R$
in the exceptional count is necessary. The inverse trace coefficient
in \eqref{eq:inverse} cannot be reduced by any fixed factor as
$l\to\infty$, even for a disjoint union of edges of a fixed weight
in $(0,1)$ with $W=I$ and $C=J$. In this example each local diagonal
is the corresponding global one, and a vanishing fraction of
eigenvalues contributes a vanishing fraction of the inverse trace.

If the local forms are only positive semidefinite,
\eqref{eq:inertia} still holds with strict inequality
$\lambda_k(C)>1$ inside the count. Apply the result to
$(1-\eps)C,(1-\eps)J$ and let $\eps\downarrow0$. Equality at one
can have high multiplicity in this situation, as a matching of
unit-weight edges shows.

\section{Multiplicity and nearby eigenvalues}\label{sec:graphs}

Let $A$ be as in Theorem~\ref{th:graph} and use balls of its
support graph throughout this section. Write
$\beta(s)=\max_i|\bball_s(i)|\le 2\Delta^s$ for $s\ge1$.
This estimate follows by counting walks from the center.
We first record the localization step explicitly.

\begin{lemma}\label{lem:centers}
For an integer $R\ge 0$ and real $x$ put $p=\#\{i:\lambda_i(A)>x\}$. The set $E$ of
vertices $i$ with $\lambda_1(A[\bball_{R+1}(i)])>x$ has size at most
$p\beta(2R+3)$.
\end{lemma}
\begin{proof}
Take a maximal collection of vertices in $E$ at pairwise distances
at least $2R+4$. The balls of radius $R+1$ at these centers are
disjoint and no two are connected by an edge. Their top vectors
extended by zero span a subspace on which the Rayleigh quotient
is strictly larger than $x$. There are at most $p$ centers. Their
balls of radius $2R+3$ cover $E$ by maximality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:graph}]
Fix an integer $l\ge1$ and set $R=3l+1$, $x=\lambda_j(A)$.
Thus $p\le j-1$. We first show that
\begin{equation}\label{eq:split}
  \#\{i:\lambda_i(C)\ge x\}
       \le (j-1)\beta(6l+5)+\frac{2n}{l+2}.
\end{equation}
If $\beta(6l+5)=n$, the first term already suffices.
If $x\le0$, every enlarged ball contains a positive edge, so
$E$ is the entire vertex set and Lemma~\ref{lem:centers} suffices.

Suppose now that $x>0$ and $\beta(6l+5)<n$.
For $i\notin E$ the top eigenvalue on $\bball_R(i)$ is strictly
below $x$. Indeed this is a proper connected subset of the
enlarged ball. A nonnegative top vector there, extended by zero,
cannot be a top vector of the enlarged ball, by irreducibility.
Remove $E$ and write $A_0,C_0$ for the remaining principal
matrices. Each radius $R$ ball of the induced graph is a subset
of the corresponding original ball. Thus we may use
\eqref{eq:inertia} on $J=A_0/x$ and $C_0/x$.
By interlacing, the deletion costs at most $|E|$ in the
count at the closed threshold. Lemma~\ref{lem:centers} gives
$|E|\le(j-1)\beta(2R+3)$, proving \eqref{eq:split}.

Put $D=\log_\Delta(n/j)$. When $D<24$, the trivial count $n$
suffices. For $D\ge24$ take $l=\lfloor D/12\rfloor$. Divide
\eqref{eq:split} by $n$ and use the degree bound for $\beta$ to get
\[
  \frac{1}{n}\#\{i:\lambda_i(C)\ge x\}
  \le 2\Delta^{6l+5-D}+\frac{2}{l+2}
  \le 2^{6-D/2}+\frac{24}{D}.
\]
On this range $(1+D)2^{6-D/2}$ decreases from $25/64$, and
$24(1+D)/D\le25$. This proves the stated constant.
For $D\to\infty$ the choice
$l=\lfloor(D-2\log_\Delta D-6)/6\rfloor$
makes the first term $O(D^{-2})$ and gives a total count
of at most $(12+o(1))n/D$.
\end{proof}

\begin{remark}[Polynomial growth]
If $\beta(r)\le M r^a$ for integers $r\ge1$, with $a>0$, the count
in \eqref{eq:split} is
$O_{M,a}(n^{a/(a+1)}j^{1/(a+1)})$. Indeed, take
$l=\lfloor(n/j)^{1/(a+1)}\rfloor$ and use $6l+5\le11l$.
This uses an upper bound on all ball sizes. The growth hypothesis
of Balla and Buci\'c \cite[Theorem~1.5]{BB} gives a lower bound
on ball sizes at selected vertices.
\end{remark}

\subsection{A spectral window}
For positive edge weights let $w_-$ and $w_+$ denote their
minimum and maximum. Write
\[
                  L=\Delta w_+/w_-\ge2.
\]
Unlike the exact count, the next statement depends on their ratio.

\begin{theorem}\label{th:window}
Suppose $0<x\le\Delta w_+$, $p=\#\{i:\lambda_i(A)>x\}$,
$|C_{ij}|\le A_{ij}$, and $C=C^*$. For $R=4l+1$, $l\ge1$, and
$0\le\delta<1$,
\begin{equation}\label{eq:window}
 \#\{i:\lambda_i(C)\ge(1-\delta)x\}
 \le 1+p\beta(2R+3)+\frac{2n}{l+2}+4\delta n L^{2R+2}.
\end{equation}
In particular for $0<\delta<1$ and $p/n\le\delta$ the left side
is at most
\begin{equation}\label{eq:polynomial}
                1+O\!\left(\frac{n}{1+\log_L(1/\delta)}\right)
\end{equation}
with an absolute constant.
\end{theorem}

\begin{proof}
Delete $E$ from Lemma~\ref{lem:centers} and, if $E$ is empty,
delete one arbitrary vertex. Write $A_0$ for the remainder.
Fix a surviving vertex $i$. The original ball of radius $R+1$
at $i$ satisfies $I-A/x\succeq0$ on its coordinates. Let $F$
be the radius $R$ ball in the remaining graph. It lies in this
original ball and is a proper subset, by connectivity and the
deletion. The compression $M$ of $I-A/x$ to the original ball
of radius $R+1$ is positive semidefinite with diagonal one.
The compression to $F$ is positive definite by strict Perron
monotonicity.

For a nonnegative $y$ supported on $F$, put $e=y^*M y$. Then
$|(My)_v|\le\sqrt e$ at every vertex of the enlarged ball by
Cauchy--Schwarz in the semidefinite form. Take a path from $i$
to the complement of $F$ in the original graph, of length at
most $R+1$, staying in $F$ until the final step. Such a path
exists since a vertex of $F$ adjacent to the exterior has
distance at most $R$ from $i$ inside $F$. For consecutive
vertices $u,v$ on it we have
\[
             y_u\le (x/w_-)(y_v+\sqrt e)\le L(y_v+\sqrt e).
\]
Starting with zero at the last vertex yields
$y_i\le 2L^{R+1}\sqrt e$. The same bound for $|y_i|$ holds
for arbitrary complex $y$ by taking absolute values.
The variational formula
\[
     (M[F]^{-1})_{ii}=\sup_{y\ne0,\ \supp y\subseteq F}
                           \frac{|y_i|^2}{y^*M y}
\]
therefore gives $a_i(R)\le 4L^{2R+2}$ on the remaining graph
with $J=A_0/x$. Use \eqref{eq:count} with $W=I$ and interlace
across the deletions to get \eqref{eq:window}. For
$D=\log_L(1/\delta)\ge32$ take $l=\lfloor D/16\rfloor$.
The two exponential terms divided by $n$ are $O(L^{5-D/2})$.
Smaller $D$ follows from the trivial bound.
\end{proof}

For fixed $L$, estimate \eqref{eq:polynomial} gives a logarithmic
denominator in $n$ at polynomially small relative widths when
$p/n$ is at most the width. At relative width $1/\log n$ the
denominator is only of order $\log\log n$. This agrees with
the scale of the examples in \cite[Theorem~1.7]{HSZZ}.
The hypothesis on the upper tail in \eqref{eq:polynomial}
can be compared with the sufficient condition
$p/n\le L^{-10/\delta}$ in \cite[Theorem~2.1]{FHSZ}.

\section{Small eigenvalues of an entrywise square}\label{sec:gram}

We give an application in which global spectral outliers, tiny
pivots and growing vertex degrees can all occur. The role of the
weights in \eqref{eq:inverse} is to measure how strongly each
coordinate is represented in a subspace.

\subsection{Statement}
Write $q\to\infty$, $\ell=\log q$. In this section $a\lesssim_* b$
means $a\le C\ell^K b$ for some fixed constants $C,K$, and
$a\asymp_* b$ allows this loss in both directions. Let $G=X^*X$
be the Gram matrix of $m$ real unit vectors $x_i$, with
\[
          G=I+P-N,\qquad B=G^{\circ2},\qquad m\asymp_* q^7.
\]
Here $P,N$ are the disjoint positive and negative parts off the
diagonal, both entrywise nonnegative, and $\circ$ denotes entrywise
product. For a subset of labels $I$, let $\one_I$ denote the diagonal
coordinate projection. All ranks refer to ordinary matrices.

\begin{theorem}\label{th:physical}
Suppose for a fixed $\gamma<1$ that
\begin{equation}\label{eq:gm}
     s=\max_{ij}P_{ij}\lesssim_*q^{-2},\qquad
     \max_{ij}N_{ij}\le\gamma,\qquad
     \max_i\sum_j N_{ij}^3\lesssim_*q .
\end{equation}
Let $Q$ be an orthogonal projection with range in the spectral
subspace of $B$ for $[0,q^{-1/4}]$. Take
\[
 \frac{\log L}{\log\ell}\longrightarrow\infty,\qquad
 L\le q^{1/100},\qquad W=L^c,\quad 0<c<1/14
\]
with $c$ fixed. Write $V$ for the spectral subspace of $XX^*$ for
$[q^3/L,q^3 L]$ and $\Pi_V$ for its orthogonal projection.
There are an index set $I$ and a subprojection $Q'\preceq Q$ with
\begin{align}
 \rank Q-\rank Q'&\le(10+o(1))\,m\frac{\log L}{\log q},
                                                 \label{eq:cost}\\
 \|\one_{I^c}Q'\|_{\op}&\le W^{-1},\qquad
       \|(1-\Pi_V)x_i\|^2\le 2/W\quad(i\in I).    \label{eq:phys}
\end{align}
In particular $|I|\ge k=\rank Q'$ and the sum of the $k$
smallest eigenvalues of $B[I]$ is $O(m/W^2)$.
\end{theorem}

For instance, take $\log L=o(\log q)$ in this range.
If the bottom $m/2-o(m)$ eigenvalues of $B$ have sum
$\lesssim_* m q^{-1/2}$, one can take $\rank Q\ge m/2-o(m)$.
We obtain $|I|\ge m/2-o(m)$ and a positive semidefinite matrix
$B'\preceq B[I]$ satisfying
\[
        \rank B'\le |I|-m/2+o(m),\qquad
        \tr(B[I]-B')=O(m/W^2).
\]
At the same time $\dim V\le mL/q^3$ by the trace of $XX^*$.
Thus both the individual vector errors and the normalized
trace error can be smaller than every fixed inverse power of
$\log q$. The small eigenvalues in this conclusion concern the
original vectors restricted to $I$. Projecting a pair of vectors
onto $V$ need not preserve the positive inner product bound in
\eqref{eq:gm}.

\subsection{A local estimate from a small spectral subspace}
Set
\[
   l=\left\lfloor\frac{\ell}{5\log L}\right\rfloor,\qquad
   J_{ij}=(1-L^{-1})N_{ij}\one_{\{N_{ij}> L^{-1}\}},\qquad
   D=J^{\circ 2},\qquad z_i=\|Qe_i\|.
\]
Here an indicator applied to a condition is scalar. All balls in
the rest of this section refer to $J$.

\begin{lemma}\label{lem:pin}
The form $M_J$ is positive definite on all balls of radius $4l+2$.
For $\alpha_i=a_i(4l+1)$ we have
\begin{equation}\label{eq:pin}
                 \alpha_i\le2L,\qquad z_i^4\alpha_i\lesssim_*1
\end{equation}
uniformly in $i$.
\end{lemma}
\begin{proof}
For any $t$ with $t^2\ge2s$ the squared negative sum in each
row on $N_{ij}>t$ is at most two. In fact let $a$ be this sum.
Test the vector $\sum_{j:N_{ij}>t}N_{ij}x_j$ against $x_i$ and
bound its squared norm to get $a^2\le a+s a^2/t^2$.
Thus the degree of $J$ is at most $2L^2$ for large $q$.
Every ball $U$ of radius $4l+2$ has size at most
$2(2L^2)^{4l+2}\le q^{7/4}$.
For nonnegative $y$ supported in $U$,
\begin{equation}\label{eq:gramlocal}
  0\le\|Xy\|^2\le\|y\|^2-(1-L^{-1})^{-1}y^*Jy+s\|y\|_1^2 .
\end{equation}
Since $s|U|\lesssim_*q^{-1/4}$, this implies
$\|J[U]\|_{\op}\le1-1/(2L)$, giving the first bound in
\eqref{eq:pin}.

Write $b_i=(J^2)_{ii}\le1$. These are the row sums of $D$.
A further useful bound is
\begin{equation}\label{eq:dd}
                    \|D\|_{\op}\le\theta=(1+\gamma^2)/2<1 .
\end{equation}
Indeed, on the ball of radius two around $i$,
\[
 \sum_j J_{ij}^2(b_j-J_{ij}^2)
         \le\sum_{k\ne i}(J^2)_{ik}^2\le b_i-b_i^2.
\]
The first inequality drops nonnegative cross terms and the second
uses the local norm on the column $J e_i$. The row sum of $D^2$
is therefore at most $(1+\gamma^2)b_i-b_i^2\le\theta^2$.

To prove the second bound in \eqref{eq:pin}, take $y\ge0$
supported on $\bball_{4l+1}(i)$, normalized by $y_i=1$, and set
$e=y^*M_Jy$. We can assume $1/(2L)\le e\le1$.
We have $\|y\|\le\sqrt{2Le}$ and
$\|y\|_1\le q^{7/8}\sqrt{2Le}$. Equation~\eqref{eq:gramlocal}
gives $\|Xy\|\le2\sqrt e$. On the ball enlarged by one step
the spectrum of $M_J$ lies in $[0,2]$. Hence
\begin{equation}\label{eq:propagate}
                 (Jy)_j\le y_j+\sqrt{2e}\quad\text{for every }j.
\end{equation}
There are no other nonzero entries of $Jy$ outside this ball.

Choose $u=\ell^{C_0}/q$ with a fixed exponent large enough that
$u^2\ge2s$. Put $N_0=N\one_{\{N\le u\}}$ entrywise,
$F=N_0^{\circ2}$, and $d_j(k)=(N_0)_{jk}^3$.
By \eqref{eq:gm},
$\|Xd_j\|^2\le\|d_j\|^2+s\|d_j\|_1^2\lesssim_*1$.
In the expansion of $\ip{Xy}{Xd_j}$, keep the negative terms
on \emph{all} rows and bound the positive terms. This gives
\begin{equation}\label{eq:yf}
   \sum_v y_v \sum_k N_{vk} d_j(k)
      \le |\ip{Xy}{Xd_j}|+
            (u^3+s\|d_j\|_1)\|y\|_1\lesssim_*\sqrt e .
\end{equation}
The last estimate uses $q^{-1}q^{7/8}\sqrt L\le1$.

Put $T=(I+D)Q$. Then $\|T\|_{\op}\le2$ and
\begin{equation}\label{eq:Trow}
    T=-FQ+T_0,\qquad
    \max_j\|e_j^*T_0\|\lesssim_* q^{-1/4}+L^{-1}.
\end{equation}
Indeed $\|BQ\|_{\op}\le q^{-1/4}$, the positive fourth sum in
row $j$ is at most $ms^4$, and on $u<N_{ij}\le1/L$ the negative
fourth sum is at most $2/L^2$. The extra scaling on the larger
entries contributes $O(L^{-2})$ in squared norm.

To propagate these estimates to $i$, define
$a_h(j)=\sqrt{(D^h)_{ji}}$. We have $a_0\le y$ and
\[
   a_{h+1}(j)=\Big(\sum_k D_{jk}a_h(k)^2\Big)^{1/2}
             \le y_j+(h+1)\sqrt{2e}
\]
by induction. For the induction step use the row sum bound on
$D$ and the triangle inequality. The contribution from $y$ is
at most $(Jy)_j$ by the comparison of Euclidean and sum norms.
Use \eqref{eq:propagate} to finish the step. This argument requires
only one extra neighborhood for every power $h$.

Expand $Q=(I+D)^{-1}T$ by the geometric series through
$H=O_\gamma(\log L)$ terms, chosen with $\theta^H\le1/L$.
The remaining operator norm is at most $1/L$ by \eqref{eq:dd}.
In the $h$th term consider row $i$ of $D^h$.
On indices $j$ with $y_j\le\sqrt e$ it has largest entry
$\lesssim_* e$ by the bound for $a_h$, so this part has
Euclidean norm $\lesssim_*\sqrt e$. Multiplication by $T$ costs
at most two.

Denote the rest of the row by $p$, so $p_j\lesssim_* y_j$
by the same bound and $0\le p_j\le1$. Its sum is at most one.
For $a,b\ge0$ we have $2a^2b^2\le a^3b+ab^3$. Applying this
inequality to each pair in the square and using symmetry gives
\[
  \|pF\|^2
  \le\sum_{j,v}p_j p_v\sum_k d_j(k)(N_0)_{vk}
  \lesssim_*\sqrt e
\]
by \eqref{eq:yf}. Thus $\|pT\|\lesssim_* e^{1/4}$ by
\eqref{eq:Trow}, since $e\ge1/(2L)$. Summing all terms gives
$z_i\lesssim_* e^{1/4}$. The inverse diagonal variational formula,
using absolute values, proves \eqref{eq:pin}.
\end{proof}

\subsection{Transfer to the covariance band}

\begin{proof}[Proof of Theorem~\ref{th:physical}]
Write
\[
  K=X^*\Pi_{<q^3/L}X,\qquad r_i=K_{ii},\qquad
  V_0=\diag(\sqrt{r_i}),\qquad
  C_{ij}=J_{ij}\frac{K_{ij}}{\sqrt{r_i r_j}},
\]
where the projection is spectral for $XX^*$ and a zero denominator
gives zero. Then $0\preceq K\preceq G$,
$\|K\|_{\HS}^2\le m q^3/L$, and $|C_{ij}|\le J_{ij}$.
We claim
\begin{equation}\label{eq:delta}
       G\circ K=V_0(I-C)V_0+\mathcal D,\qquad
                      \|\mathcal D\|_{\HS}^2\lesssim_*m/L .
\end{equation}
To see this, first note $\sum_{ij}G_{ij}^4\lesssim_*m$ by
\eqref{eq:gm} up to $u$ and the squared row estimate above $u$.
By the Schur product theorem $0\preceq K^{\circ2}\preceq B$,
so $\sum_{ij}K_{ij}^4\le\sum_{ij}G_{ij}^4$ by eigenvalue monotonicity.
The positive cells in the squared norm of $\mathcal D$ cost
$\lesssim_*q^3\sqrt m$ by Cauchy--Schwarz and $m^2s^4\lesssim_*q^6$.
On the shallow negative cells, nonnegativity of
$\tr(G K^{\circ2})$ gives
\[
  \sum_{N_{ij}\le u} N_{ij}^2 K_{ij}^2
    \le u\sum_{ij}N_{ij}K_{ij}^2
    \le u(m+s\|K\|_{\HS}^2)\lesssim_*m/L .
\]
Here $K^{\circ2}$ is multiplied with $G$ by ordinary matrix
multiplication inside the trace. On $u<N_{ij}\le 1/L$, the total
negative fourth sum is at most $2m/L^2$. Cauchy--Schwarz with
$\sum K_{ij}^4$ gives the claimed order. The scaling of $J$ on
the rest costs at most $2m/L^2$, and the diagonal error vanishes.
This proves \eqref{eq:delta}.

Take $\mathcal W=\diag(z_i^4+1/L)$.
Theorem~\ref{th:main} applied with this weight and
Lemma~\ref{lem:pin} give a subspace of codimension at most
$\lceil 2m/(l+2)\rceil$ on which $I-C$ is positive definite,
with an isometry $U$ onto it satisfying
\begin{equation}\label{eq:winverse}
 T_0=U^*(I-C)U,\qquad
          \tr\big(\mathcal W U T_0^{-1}U^*\big)\lesssim_*m .
\end{equation}
Explicitly, discard the smallest $\lceil 2m/(l+2)\rceil$
eigenvalues of $\mathcal W^{-1/2}(I-C)\mathcal W^{-1/2}$
and map the remaining subspace by $\mathcal W^{-1/2}$. In
the resulting basis the trace in \eqref{eq:winverse} is exactly
the sum of the retained reciprocals. This follows from the
change of basis in Proposition~\ref{prop:compression}.

Require $V_0 x\in\operatorname{ran} U$ on a subspace of
$\operatorname{ran}Q$, with projection $Q_1$. This costs at most
$\lceil 2m/(l+2)\rceil$ dimensions. Set $Y=V_0 Q_1$. Then
\[
  0\le\tr\big(Y^*(I-C)Y\big)
        =\tr\big(Q_1(G\circ K-\mathcal D)\big)
        \lesssim_*m L^{-1/2}
\]
because $0\preceq G\circ K\preceq B$ and
$\|Q_1\|_{\HS}\le\sqrt m$. Factor
$Y=U T_0^{-1/2} T_0^{1/2} U^*Y$ and use
\eqref{eq:winverse}. The product bound for the nuclear norm
$\|\cdot\|_*$ gives
\begin{equation}\label{eq:nucleus}
     \|\diag(z_i^2)Y\|_*
       \le\|\diag(z_i^2)U T_0^{-1/2}\|_{\HS}
                       \|T_0^{1/2}U^*Y\|_{\HS}
       \lesssim_* m L^{-1/4}.
\end{equation}

For the last rank loss use the polar decomposition of
$F_1=\one_A Q_1$, where $A=\{i:r_i>1/W\}$.
Write $F_1=U_1 |F_1|$ with $U_1$ a partial isometry and
$t_i=(F_1U_1^*)_{ii}$. These numbers are nonnegative, vanish
outside $A$ and sum to $\|F_1\|_*$. By Cauchy--Schwarz on the
rows, $t_i\le\|Q_1e_i\|\le z_i$. Pair the matrix in
\eqref{eq:nucleus} with $\one_A U_1$. Nuclear norm duality
and the power mean inequality give
\[
   m L^{-1/4}\ell^{O(1)}
       \ge\sum_{i\in A}z_i^2\sqrt{r_i}\,t_i
       \ge W^{-1/2}\sum_i t_i^3
       \ge W^{-1/2}\|F_1\|_*^3/m^2 .
\]
Exclude from $\operatorname{ran}Q_1$ the right singular vectors
of $F_1$ with singular value above $1/W$. Their number is at most
\[
           W\|F_1\|_*\lesssim_* m L^{-1/12} W^{7/6}
                                          =o(m/\ell)
\]
since $c<1/14$. On the resulting subspace the coordinate
restriction to $A$ has operator norm at most $1/W$.

Finally $\|G\|_{\HS}^2\lesssim_*m q^3$. The positives and entries
with $N_{ij}\le q^{-2}$ cost at most $m^2(s^2+q^{-4})$ besides
the diagonal, and on the rest $N_{ij}^2\le q^2 N_{ij}^3$.
Thus the trace of $XX^*$ above $q^3L$ is $\lesssim_*m/L$.
There are only $o(m/\ell)$ labels on which the squared projection
onto these high modes exceeds $1/W$. Require zero on those
coordinates and call the final projection $Q'$. Let $I$ be the
labels outside both excluded sets of coordinates.
Now \eqref{eq:phys} holds and \eqref{eq:cost} follows from
$2/(l+2)\le10\log L/\ell$.

To finish, let $Z$ have columns $x_i\otimes x_i$ and $Z_I$
denote its restriction to the columns in $I$. Coordinate restriction
to $I$ has smallest singular value at least $\sqrt{1-W^{-2}}$ on
$\operatorname{ran}Q'$. Moreover
\[
       \|Z_I Q'[I,:]\|_{\HS}
       \le \|Z Q'\|_{\HS}
              +\|Z_{I^c}\|_{\HS}\|\one_{I^c}Q'\|_{\op}
       \le\sqrt m\,(q^{-1/8}+W^{-1}).
\]
The colon denotes the full column set. Orthonormalize the restricted
range, at cost at most $(1-W^{-2})^{-1/2}$, and apply the minimum
trace principle to $B[I]=Z_I^* Z_I$. This proves the assertion.
\end{proof}

\section*{Scope and reproducibility}
The proofs are finite-dimensional, apart from taking limits in
the application to Gram matrices. The accompanying rational checks
illustrate the first-return calculation and the local identities,
including a graph for which the global form is indefinite.
No numerical estimate enters the proofs. Theorem~\ref{th:physical}
is a conditional statement about the indicated Gram matrices. A
comparison for all potentials in the real mutually unbiased basis
problem would require further arguments.

The calculations include all 720 orders of a six-vertex weighted
graph and a separate computation of normalized first returns by
continued fractions on five even cycles. None of these finite
tests is a formal verification of a theorem.

\medskip
\noindent\emph{Disclosure.} OpenAI Codex generated the mathematical
arguments, computations and text under the author's direction.
The author takes responsibility for the claims. This preprint has
not undergone external peer review. Theorem and question numbers
refer to the indicated preprint versions.


\begin{thebibliography}{99}

\bibitem{BB}
I.~Balla and M.~Buci\'c,
\emph{Equiangular lines via improved eigenvalue multiplicity},
\arx{2409.16219v3} (2025).

\bibitem{FHSZ}
M.~Fraczyk, B.~Hayes, M.~Sudan and Y.~Zhao,
\emph{Spectral non-concentration near the top for unimodular random graphs},
\arx{2401.07165v1} (2024).

\bibitem{GL}
C.~Ge and S.~Liu, \emph{Equiangular lines via nodal domains},
\arx{2507.09511v1} (2025).

\bibitem{HSZZ}
M.~Haiman, C.~Schildkraut, S.~Zhang and Y.~Zhao,
\emph{Graphs with high second eigenvalue multiplicity},
\arx{2109.13131v3} (2023), \doiurl{10.1112/blms.12647}.

\bibitem{JTYZZ}
Z.~Jiang, J.~Tidor, Y.~Yao, S.~Zhang and Y.~Zhao,
\emph{Equiangular lines with a fixed angle},
Ann. of Math. (2) \textbf{194} (2021), 729--743,
\doiurl{10.4007/annals.2021.194.3.3}, \arx{1907.12466v5}.

\bibitem{KY}
L.~Yu.~Kolotilina and A.~Yu.~Yeremin,
\emph{Factorized sparse approximate inverse preconditionings I. Theory},
SIAM J. Matrix Anal. Appl. \textbf{14} (1993), 45--58,
\doiurl{10.1137/0614004}.

\bibitem{MJW}
D.~M.~Malioutov, J.~K.~Johnson and A.~S.~Willsky,
\emph{Walk-sums and belief propagation in Gaussian graphical models},
\href{https://jmlr.org/papers/v7/malioutov06a.html}{J. Mach. Learn. Res.
\textbf{7} (2006), 2031--2064}.

\bibitem{MRS}
T.~McKenzie, P.~M.~R.~Rasmussen and N.~Srivastava,
\emph{Support of closed walks and second eigenvalue multiplicity
of the normalized adjacency matrix}, \arx{2007.12819v3} (2023).

\bibitem{SKO}
F.~Sch\"afer, M.~Katzfuss and H.~Owhadi,
\emph{Sparse Cholesky factorization by Kullback--Leibler minimization},
\arx{2004.14455v3} (2021), \doiurl{10.1137/20M1336254}.

\bibitem{Zhao}
Y.~Zhao, \emph{Equiangular lines and eigenvalue multiplicities},
\arx{2410.20738v1} (2024).

\end{thebibliography}
\end{document}